\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\let\oldus\_
\renewcommand{\_}{\oldus\allowbreak}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Hall's Marriage Theorem, Systems of Distinct Representatives, and Regular Bipartite Matchings in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{HallMarriage.lean}, namespace \texttt{CombinatorialMatching}) of the core theory of finite bipartite matching and systems of distinct representatives. Built entirely from scratch over duplicate-free lists (\texttt{Nodup}) with zero Mathlib or external imports, the development machine-checks: (i) finite-set cardinality infrastructure including deduplication, element erasure, set difference and intersection partitions, cardinality monotonicity, injection cardinality bounds, and surjectivity of injections between equinumerous finite sets; (ii) Hall's Marriage Theorem (\texttt{hall\_marriage}, \texttt{hall\_marriage\_of\_nonempty}) establishing that a finite family $F : \alpha \to \mathsf{List}\,\beta$ over a duplicate-free index set $I$ admits a system of distinct representatives if and only if $|S| \le |N(S)|$ for every $S \subseteq I$, proved via strong induction using the Halmos--Vaughan critical-subset split; (iii) the Marshall Hall / Ore Deficiency Theorem (\texttt{hall\_deficiency\_iff}, \texttt{hall\_deficiency}), characterizing partial matchings of size at least $|I| - d$ via augmentation with $d$ dummy elements; and (iv) bipartite edge double counting (\texttt{double\_count\_edges}), the K\"onig--Frobenius Regular Bipartite Matching Theorem (\texttt{regular\_bipartite\_matching}), and K\"onig's 1-Factorization Theorem (\texttt{regular\_bipartite\_decomposition}) decomposing every $k$-regular finite bipartite graph into $k$ pairwise edge-disjoint perfect matchings. All 50 theorems and 17 audited headline declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}

Hall's Marriage Theorem \cite{hall1935} is a cornerstone of finite combinatorics and graph theory. It characterizes when a finite family of finite sets admits a system of distinct representatives (SDR)---equivalently, when a finite bipartite graph admits a matching saturating one side of its bipartition---through a simple neighborhood cardinality inequality. Beyond its classical statement, Hall's theorem directly drives two major extensions: the Marshall Hall / Ore deficiency theorem \cite{mhall1948,ore1955}, which quantifies maximum matching size in terms of maximum neighborhood deficiency, and the K\"onig--Frobenius regular bipartite matching theorem \cite{konig1916,frobenius1917} together with K\"onig's 1-factorization theorem decomposing every $k$-regular bipartite graph into $k$ edge-disjoint perfect matchings.

This paper accompanies a single-file, zero-dependency Lean~4.37.1 formalization (\texttt{HallMarriage.lean}, namespace \texttt{CombinatorialMatching}, 1{,}028 lines, 50 theorems) verified directly against the Lean~4.37.1 kernel without Mathlib, custom axioms, \texttt{sorry}, or \texttt{native\_decide}. The verbatim verification log and \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Finite Set Utilities over Duplicate-Free Lists}

To remain completely self-contained in pure Lean~4 without Mathlib's \texttt{Finset} library, we represent finite sets as lists satisfying an inductive duplicate-free predicate \texttt{Nodup}:
\[
\mathsf{Nodup}\,[] \qquad\text{and}\qquad a \notin l \;\land\; \mathsf{Nodup}\,l \implies \mathsf{Nodup}\,(a :: l).
\]
Over any type with decidable equality, we define computable list deduplication (\texttt{dedup}), first-occurrence erasure (\texttt{eraseFirst}), full erasure (\texttt{eraseElem}), set difference (\texttt{listDiff}), and set intersection (\texttt{listInter}).

\begin{lemma}[Finite Cardinality Principles]
Let $\alpha, \beta$ be types with decidable equality (as required for membership/erasure) and let $l_1, l_2$ be lists.
\begin{enumerate}
\item \emph{Monotonicity} (\texttt{nodup\_length\_le\_of\_subset}): If $\mathsf{Nodup}\,l_1$ and $\forall x \in l_1,\, x \in l_2$, then $|l_1| \le |l_2|$.
\item \emph{Extensionality of cardinality} (\texttt{nodup\_length\_eq\_of\_equiv}): If $\mathsf{Nodup}\,l_1$, $\mathsf{Nodup}\,l_2$, and $\forall x,\, (x \in l_1 \iff x \in l_2)$, then $|l_1| = |l_2|$.
\item \emph{Injection cardinality bound} (\texttt{card\_le\_of\_inj}): If $\mathsf{Nodup}\,l_1$ and $f : \alpha \to \beta$ maps $l_1$ injectively into $l_2$, then $|l_1| \le |l_2|$.
\item \emph{Pigeonhole surjectivity} (\texttt{surj\_of\_inj\_eq\_length}): If $\mathsf{Nodup}\,l_1$, $\mathsf{Nodup}\,l_2$, $|l_1| = |l_2|$, and $f : \alpha \to \beta$ maps $l_1$ injectively into $l_2$, then $\forall y \in l_2,\, \exists x \in l_1,\, f(x) = y$.
\item \emph{Subset complement partition} (\texttt{length\_diff\_add\_subset}): If $\mathsf{Nodup}\,I$, $\mathsf{Nodup}\,S$, and $S \subseteq I$, then $|S| + |I \setminus S| = |I|$.
\end{enumerate}
\end{lemma}
\begin{proof}
Item~(1) proceeds by induction on $\mathsf{Nodup}\,l_1$, peeling the head element $a$ from $l_2$ via \texttt{eraseFirst} so that $|l_2| = |\mathrm{eraseFirst}\,a\,l_2| + 1$ without assuming $\mathsf{Nodup}\,l_2$. Item~(2) follows by antisymmetry, and item~(3) applies~(1) to the duplicate-free image $l_1.\mathrm{map}\,f$ (\texttt{nodup\_map\_of\_inj}). For~(4), if some $y \in l_2$ is missed by $l_1.\mathrm{map}\,f$, then $l_1.\mathrm{map}\,f \subseteq \mathrm{eraseElem}\,y\,l_2$, yielding $|l_1| \le |l_2| - 1 < |l_2|$, a contradiction. Item~(5) combines \texttt{length\_filter\_add\_filter\_not} with the membership equivalence between $S$ and $I \cap S$.
\end{proof}

\section{Bipartite Families and Hall's Marriage Theorem}

\begin{definition}[Neighborhoods, Hall's Condition, and Matchings]
Let $F : \alpha \to \mathsf{List}\,\beta$ be a family of finite subsets of $\beta$ indexed by a finite duplicate-free list $I : \mathsf{List}\,\alpha$.
\begin{itemize}
\item For any list $S : \mathsf{List}\,\alpha$, its \emph{neighborhood union} (\texttt{neighborUnion}) is $N_F(S) := \mathrm{dedup}(S.\mathrm{flatMap}\,F)$, which satisfies $\mathsf{Nodup}(N_F(S))$ and $y \in N_F(S) \iff \exists x \in S,\, y \in F(x)$.
\item The family $(F, I)$ satisfies \emph{Hall's Marriage Condition} (\texttt{HallCond F I}) if
\[
\forall S : \mathsf{List}\,\alpha,\quad \mathsf{Nodup}\,S \;\land\; (\forall x \in S,\, x \in I) \implies |S| \le |N_F(S)|.
\]
\item The family $(F, I)$ admits a \emph{System of Distinct Representatives / Injective Matching} (\texttt{HasMatching F I}) if there exists $f : \alpha \to \beta$ such that
\[
(\forall x \in I,\, f(x) \in F(x)) \quad\land\quad (\forall x, y \in I,\, f(x) = f(y) \implies x = y).
\]
\end{itemize}
\end{definition}

Note a subtle type-theoretic edge case for total functions $f : \alpha \to \beta$: when $I = []$, \texttt{HallCond F []} holds vacuously even if $\beta$ is empty, whereas inhabiting $f : \alpha \to \beta$ requires a default element of $\beta$. We therefore state the general equivalence with \texttt{[Nonempty $\beta$]} (\texttt{hall\_marriage}) and separately establish \texttt{hall\_marriage\_of\_nonempty}, which removes \texttt{[Nonempty $\beta$]} whenever $I \neq []$ (since Hall's condition on a singleton $[x_0] \subseteq I$ produces an element $y_0 \in F(x_0)$).

\begin{theorem}[Hall's Marriage Theorem \cite{hall1935,halmos1950}]
Let $\alpha, \beta$ have decidable equality, let $F : \alpha \to \mathsf{List}\,\beta$, and let $I : \mathsf{List}\,\alpha$ satisfy $\mathsf{Nodup}\,I$.
\begin{enumerate}
\item (\texttt{hall\_necessary}) $\mathsf{HasMatching}\,F\,I \implies \mathsf{HallCond}\,F\,I$.
\item (\texttt{hall\_marriage}) Assuming $\mathsf{Nonempty}\,\beta$, $\mathsf{HasMatching}\,F\,I \iff \mathsf{HallCond}\,F\,I$.
\item (\texttt{hall\_marriage\_of\_nonempty}) Without assuming $\mathsf{Nonempty}\,\beta$, if $I \neq []$, then $\mathsf{HasMatching}\,F\,I \iff \mathsf{HallCond}\,F\,I$.
\end{enumerate}
\end{theorem}
\begin{proof}
For necessity, if $f$ is a matching for $(F, I)$ and $S \subseteq I$ is duplicate-free, then $f$ maps $S$ injectively into $N_F(S)$, so $|S| \le |N_F(S)|$ by \texttt{card\_le\_of\_inj}.

For sufficiency (\texttt{hall\_sufficient\_aux}), we prove $\forall F\, I,\, |I| \le n \to \mathsf{Nodup}\,I \to \mathsf{HallCond}\,F\,I \to \mathsf{HasMatching}\,F\,I$ by strong induction on $n \in \mathbb{N}$ following the Halmos--Vaughan split \cite{halmos1950}. The case $I = []$ is immediate via a default element of $\beta$. For $I = x_0 :: I'$ with $|I| \le n + 1$, we distinguish two cases using classical excluded middle on the existence of a \emph{tight proper nonempty subset} $S \subset I$ (\texttt{IsTightProper}), i.e., $\mathsf{Nodup}\,S$, $S \subseteq I$, $0 < |S| < |I|$, and $|N_F(S)| = |S|$:
\begin{itemize}
\item \textbf{Critical case} ($\exists S$ tight, proper, nonempty): Since $|S| \le n$ and \texttt{HallCond F S} inherits from $I$, the induction hypothesis yields a matching $f_1$ for $(F, S)$ with $f_1(S) \subseteq N_F(S)$. Set $R := I \setminus S$ and $F'(x) := F(x) \setminus N_F(S)$. By \texttt{length\_diff\_add\_subset}, $|S| + |R| = |I|$, so $|R| \le n$. For any duplicate-free $T \subseteq R$, $T$ and $S$ are disjoint, so $T \mathbin{++} S$ is duplicate-free and contained in $I$. Moreover, every $y \in N_F(T \mathbin{++} S)$ lies either in $N_F(S)$ or in $N_{F'}(T)$, giving
\[
|T| + |S| = |T \mathbin{++} S| \le |N_F(T \mathbin{++} S)| \le |N_{F'}(T) \mathbin{++} N_F(S)| = |N_{F'}(T)| + |S|,
\]
hence $|T| \le |N_{F'}(T)|$. Thus $(F', R)$ satisfies Hall's condition, and the induction hypothesis gives a matching $f_2$ for $(F', R)$ whose image is disjoint from $N_F(S)$. Gluing $f(x) := \text{if } x \in S \text{ then } f_1(x) \text{ else } f_2(x)$ yields a matching for $(F, I)$.
\item \textbf{Non-critical case} (no tight proper nonempty subset exists): Hall's condition on $[x_0]$ gives $1 \le |N_F([x_0])|$, so there exists $y_0 \in F(x_0)$. Define $F'(x) := \mathrm{eraseElem}\,y_0\,(F(x))$ on $I'$ ($|I'| \le n$). For any nonempty duplicate-free $T \subseteq I'$, we have $0 < |T| \le |I'| < |I|$, so non-criticality forces $|T| + 1 \le |N_F(T)|$. Since $N_F(T) \subseteq y_0 :: N_{F'}(T)$, monotonicity yields $|N_F(T)| \le |N_{F'}(T)| + 1$, whence $|T| \le |N_{F'}(T)|$. Applying the induction hypothesis to $(F', I')$ gives a matching $f'$ avoiding $y_0$, and setting $f(x) := \text{if } x = x_0 \text{ then } y_0 \text{ else } f'(x)$ completes the induction.
\end{itemize}
\end{proof}

\section{The Marshall Hall / Ore Deficiency Theorem}

When Hall's condition fails by at most a bounded deficit $d \in \mathbb{N}$, one still obtains a matching saturating all but at most $d$ indices \cite{mhall1948,ore1955}.

\begin{definition}[Deficiency Condition and Partial Matchings]
Say $(F, I)$ satisfies \emph{Hall's condition with deficiency $d$} (\texttt{HallDeficiencyCond F I d}) if
\[
\forall S : \mathsf{List}\,\alpha,\quad \mathsf{Nodup}\,S \;\land\; (\forall x \in S,\, x \in I) \implies |S| \le |N_F(S)| + d.
\]
Say $(F, I)$ admits a \emph{partial matching of size at least $k$} (\texttt{HasPartialMatching F I k}) if there exists a duplicate-free $J \subseteq I$ with $k \le |J|$ and $\mathsf{HasMatching}\,F\,J$.
\end{definition}

\begin{theorem}[Marshall Hall / Ore Deficiency Theorem \cite{mhall1948,ore1955}]
Let $\alpha, \beta$ have decidable equality with $\mathsf{Nonempty}\,\beta$, let $F : \alpha \to \mathsf{List}\,\beta$, let $I : \mathsf{List}\,\alpha$ satisfy $\mathsf{Nodup}\,I$, and let $d \in \mathbb{N}$.
\begin{enumerate}
\item (\texttt{hall\_deficiency\_iff}) There exists a duplicate-free $J \subseteq I$ with $|I| \le |J| + d$ and $\mathsf{HasMatching}\,F\,J$ if and only if $\mathsf{HallDeficiencyCond}\,F\,I\,d$.
\item (\texttt{hall\_deficiency}) In particular, $\mathsf{HallDeficiencyCond}\,F\,I\,d \implies \mathsf{HasPartialMatching}\,F\,I\,(|I| - d)$.
\end{enumerate}
\end{theorem}
\begin{proof}
For necessity (\texttt{hall\_deficiency\_necessary}), split any duplicate-free $S \subseteq I$ into $S_{\mathrm{in}} = S \cap J$ and $S_{\mathrm{out}} = S \setminus J$. By \texttt{hall\_necessary} on $J$ and neighborhood monotonicity, $|S_{\mathrm{in}}| \le |N_F(S_{\mathrm{in}})| \le |N_F(S)|$. Meanwhile $S_{\mathrm{out}} \subseteq I \setminus J$ gives $|S_{\mathrm{out}}| \le |I \setminus J| = |I| - |J| \le d$, so $|S| \le |N_F(S)| + d$.

For sufficiency, augment the codomain to $\beta \oplus \mathrm{Fin}\,d$ using the complete duplicate-free enumeration \texttt{finList d} of $\mathrm{Fin}\,d$, and define
\[
F_{\mathrm{aug}}(x) := F(x).\mathrm{map}\,\mathrm{Sum.inl} \;\mathbin{++}\; (\mathrm{finList}\,d).\mathrm{map}\,\mathrm{Sum.inr}
\]
(\texttt{augmentFamily}). For every nonempty duplicate-free $S \subseteq I$, the disjoint union of $N_F(S).\mathrm{map}\,\mathrm{Sum.inl}$ and $(\mathrm{finList}\,d).\mathrm{map}\,\mathrm{Sum.inr}$ is duplicate-free of length $|N_F(S)| + d$ and embeds into $N_{F_{\mathrm{aug}}}(S)$, so \texttt{HallDeficiencyCond F I d} implies \texttt{HallCond $F_{\mathrm{aug}}$ I}. Applying \texttt{hall\_sufficient} yields a matching $g : \alpha \to \beta \oplus \mathrm{Fin}\,d$ on $I$. Partition $I$ into $J = \{x \in I : g(x) \in \mathrm{Sum.inl}(\beta)\}$ and $K = \{x \in I : g(x) \in \mathrm{Sum.inr}(\mathrm{Fin}\,d)\}$. Injectivity of $g$ into the $d$ dummy elements yields $|K| \le d$ via \texttt{card\_le\_of\_inj}, so $|I| = |J| + |K| \le |J| + d$, and projecting $g$ onto $\beta$ yields a matching of $F$ on $J$.
\end{proof}

\section{Regular Bipartite Graphs, K\"onig--Frobenius, and 1-Factorization}

We represent a finite bipartite graph (\texttt{BipartiteGraph $\alpha$ $\beta$}) by duplicate-free vertex lists $L = G.\mathrm{left}$, $R = G.\mathrm{right}$ and a Boolean adjacency predicate $\mathrm{adj} : \alpha \to \beta \to \mathsf{Bool}$, with right-neighborhood $G.\mathrm{rightNeighbors}(x) = R.\mathrm{filter}(\mathrm{adj}\,x)$ and left-neighborhood $G.\mathrm{leftNeighbors}(y) = L.\mathrm{filter}(\lambda x.\,\mathrm{adj}\,x\,y)$. A graph $G$ is \emph{$k$-regular} (\texttt{IsRegular G k}) if every $x \in L$ and every $y \in R$ have degree $k$. A \emph{perfect matching} (\texttt{IsPerfectMatching G f}) is a bijection $f : L \to R$ with $\mathrm{adj}\,x\,(f(x)) = \mathsf{true}$ for all $x \in L$.

\begin{lemma}[Bipartite Edge Double Counting]
For any adjacency function $\mathrm{adj} : \alpha \to \beta \to \mathsf{Bool}$ and any lists $S : \mathsf{List}\,\alpha$, $T : \mathsf{List}\,\beta$,
\[
\sum_{x \in S} |\{y \in T : \mathrm{adj}\,x\,y\}| \;=\; \sum_{y \in T} |\{x \in S : \mathrm{adj}\,x\,y\}|
\]
(\texttt{double\_count\_edges}).
\end{lemma}
\begin{proof}
Direct induction on $S$, decomposing each right-hand term for $x :: xs$ into the indicator $\text{if } \mathrm{adj}\,x\,y \text{ then } 1 \text{ else } 0$ plus the tail count, and identifying the sum of indicators over $T$ with $|T.\mathrm{filter}(\mathrm{adj}\,x)|$.
\end{proof}

\begin{theorem}[K\"onig--Frobenius Regular Bipartite Matching \cite{konig1916,frobenius1917}]
Let $G : \mathrm{BipartiteGraph}\,\alpha\,\beta$ be $k$-regular with $k > 0$.
\begin{enumerate}
\item (\texttt{regular\_bipartite\_card\_eq}) $|G.\mathrm{left}| = |G.\mathrm{right}|$.
\item (\texttt{regular\_bipartite\_hall}) Assuming decidable equality on $\alpha, \beta$, $G.\mathrm{rightNeighbors}$ satisfies \texttt{HallCond} on $G.\mathrm{left}$.
\item (\texttt{regular\_bipartite\_matching}) Assuming additionally $\mathsf{Nonempty}\,\beta$, $G$ admits a perfect matching.
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), double counting over $(G.\mathrm{left}, G.\mathrm{right})$ gives $k |G.\mathrm{left}| = k |G.\mathrm{right}|$, and cancelling $k > 0$ yields $|G.\mathrm{left}| = |G.\mathrm{right}|$. For (2), given duplicate-free $S \subseteq G.\mathrm{left}$, let $T := N_{G.\mathrm{rightNeighbors}}(S) \subseteq G.\mathrm{right}$. Every $x \in S$ has all $k$ of its neighbors inside $T$, while every $y \in T$ has at most $k$ neighbors inside $S$. Hence by \texttt{double\_count\_edges},
\[
k |S| \le \mathrm{sumLeft}\,G.\mathrm{adj}\,S\,T = \mathrm{sumRight}\,G.\mathrm{adj}\,S\,T \le k |T|,
\]
and cancelling $k > 0$ gives $|S| \le |T|$. For (3), \texttt{hall\_sufficient} produces an injective matching $f$ from $G.\mathrm{left}$ into $G.\mathrm{right}$ along edges of $G$, which is automatically surjective onto $G.\mathrm{right}$ by \texttt{surj\_of\_inj\_eq\_length} and~(1).
\end{proof}

Iteratively peeling off perfect matchings via \texttt{BipartiteGraph.removeMatching} yields K\"onig's 1-factorization theorem.

\begin{corollary}[K\"onig's 1-Factorization Theorem \cite{konig1916}]
For every $k \in \mathbb{N}$ and every $k$-regular finite bipartite graph $G : \mathrm{BipartiteGraph}\,\alpha\,\beta$ (with decidable equality and $\mathsf{Nonempty}\,\beta$), there exists a list $ms$ of $k$ perfect matchings of $G$ that partition the edge set of $G$: for every $x \in G.\mathrm{left}$ and $y \in G.\mathrm{right}$, $G.\mathrm{adj}\,x\,y = \mathsf{true} \iff \exists f \in ms,\, f(x) = y$, and the images $(f(x))_{f \in ms}$ are pairwise distinct for each $x \in G.\mathrm{left}$ (\texttt{regular\_bipartite\_decomposition}).
\end{corollary}
\begin{proof}
By induction on $k$. For $k = 0$, $G$ has no edges and $ms = []$ suffices. For $k + 1$, \texttt{regular\_bipartite\_matching} yields a perfect matching $f$ of $G$. Deleting the edges $\{(x, f(x)) : x \in G.\mathrm{left}\}$ decreases every left- and right-degree by exactly $1$ (\texttt{removeMatching\_regular}), producing a $k$-regular graph to which the induction hypothesis applies.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{HallMarriage.lean} (1{,}028 lines, 46{,}012 bytes, 50 theorems) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and zero custom axioms. Table~\ref{tab:axioms} lists all 17 \texttt{\#print axioms} declarations audited verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Subset cardinality bound & \texttt{nodup\_length\_le\_of\_subset} & \texttt{propext, Classical.choice, Quot.sound} \\
Equiv.\ cardinality equality & \texttt{nodup\_length\_eq\_of\_equiv} & \texttt{propext, Classical.choice, Quot.sound} \\
Injection cardinality bound & \texttt{card\_le\_of\_inj} & \texttt{propext, Classical.choice, Quot.sound} \\
Pigeonhole surjectivity & \texttt{surj\_of\_inj\_eq\_length} & \texttt{propext, Classical.choice, Quot.sound} \\
Subset-difference partition & \texttt{length\_diff\_add\_subset} & \texttt{propext, Classical.choice, Quot.sound} \\
Hall necessity & \texttt{hall\_necessary} & \texttt{propext, Classical.choice, Quot.sound} \\
Hall sufficiency & \texttt{hall\_sufficient} & \texttt{propext, Classical.choice, Quot.sound} \\
Hall's Marriage Theorem & \texttt{hall\_marriage} & \texttt{propext, Classical.choice, Quot.sound} \\
Hall (nonempty index) & \texttt{hall\_marriage\_of\_nonempty} & \texttt{propext, Classical.choice, Quot.sound} \\
Deficiency necessity & \texttt{hall\_deficiency\_necessary} & \texttt{propext, Classical.choice, Quot.sound} \\
Ore deficiency iff & \texttt{hall\_deficiency\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Deficiency matching bound & \texttt{hall\_deficiency} & \texttt{propext, Classical.choice, Quot.sound} \\
Bipartite double counting & \texttt{double\_count\_edges} & \texttt{propext, Classical.choice, Quot.sound} \\
Regular side equality & \texttt{regular\_bipartite\_card\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Regular Hall condition & \texttt{regular\_bipartite\_hall} & \texttt{propext, Classical.choice, Quot.sound} \\
K\"onig--Frobenius theorem & \texttt{regular\_bipartite\_matching} & \texttt{propext, Classical.choice, Quot.sound} \\
K\"onig 1-factorization & \texttt{regular\_bipartite\_decomposition} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of \texttt{HallMarriage.lean} (namespace \texttt{CombinatorialMatching}; verbatim log archived in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}